\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Leb}{\mathcal{L}^1}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\Rf}{R^{\flat}}
\newcommand{\At}{\widetilde A}
\newcommand{\at}{\widetilde a}
\newcommand{\zenododoi}{10.5281/zenodo.25646755}
\setlist{itemsep=2pt,topsep=4pt}

\title{Every barrier of the unit disc has length at least $3.22$}
\author{Junhui Choi\thanks{Independent researcher. The proof, the certificate, the programs and the text were produced by the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The certificate and the programs are available at \href{https://doi.org/\zenododoi}{doi:\zenododoi}.}}
\date{26 December 2026 \quad (version 1, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={Every barrier of the unit disc has length at least 3.22}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
A barrier, or opaque set, of the unit disc is a set in the plane that meets every line that meets the disc. The paper gives a computer-assisted proof that every barrier has length at least $3.22$, where length means one-dimensional Hausdorff measure. The barrier may be disconnected, it may leave the disc, and no regularity is assumed. The classical lower bound is $\pi$ (Jones 1964), and the largest lower bound found in a literature search between 24 and 26 December 2026 was $\pi+8.94\cdot10^{-5}$ (Tanaka, December 2026). The shortest known barrier has length $4.7998\ldots$. The proof follows the approach of Kiderlen and of the author's paper on the unit square: if the direction of a projection changes, parts of the barrier whose projections change places produce overlap. The amplitudes of the projections are replaced by their smallest future values, which removes the loss terms for decreasing amplitudes, and the resulting inequality is averaged over all rotations. The bound then follows if a certain function of two elements of the barrier is bounded below by a positive constant. For a table of $460\,512$ multipliers this is verified rigorously by two programs that were written separately. One of them does not depend on the accuracy of the elementary functions of a standard library. The proof, the certificate, the programs and the text were produced by an AI system, Claude Opus 5.6, in a project initiated and directed by the author, who has no mathematical training beyond school level and has not checked the mathematical argument. The result has not been peer reviewed. Some short parts of the written proof have been checked in Lean~4; the proof as a whole has not been formalized.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $D=\{z\in\R^2:|z|\le1\}$. A set $B\subset\R^2$ is called a \emph{barrier} or an \emph{opaque set} of $D$ if every line that meets $D$ also meets $B$. A barrier need not be connected, and parts of it may lie outside $D$. The \emph{length} $|B|$ of $B$ is its one-dimensional Hausdorff outer measure, so it is defined for every set. How short can a barrier be? One can think of a straight pipe that passes under a circular field in an unknown position, and of trenches that are certain to hit it. Table~\ref{tab:bounds} lists the lower bounds that are relevant here. The shortest known barrier consists of three pieces and has length $4.7998\ldots$. According to~\cite{KP,Gon} it is due to Makai~\cite{Makai}; certified digits of its length were computed in~\cite{Gon}. The smallest possible length is also called the \emph{beam detection constant}, see~\cite{KP,Gon}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25,line cap=round]
\draw[gray] (0,0) circle (1);
\draw[very thick] (-1,1) -- (-1,0) arc (180:360:1) -- (1,1);
\begin{scope}[xshift=2.6cm,yshift=-0.9cm,scale=1.9]
\draw[gray] (-0.05,0) -- (1.85,0);
\draw[very thick] (0.25,0.85) -- (0.62,0.98) node[right] {$b$};
\draw[very thick] (0.85,0.25) -- (1.2,0.42) node[right] {$c$};
\draw[dashed] (0.435,0.915) -- (0.435,0) (1.025,0.335) -- (1.025,0);
\draw[dotted,thick] (0.435,0.915) -- (1.3658,0);
\end{scope}
\end{tikzpicture}
\caption{Left: a simple barrier of length $\pi+2$, a half circle and two tangent segments. Right: two parts $b$ and $c$ of a barrier and their projections to a horizontal line (dashed). If the direction of the projection is changed, the projection of a point moves with a velocity equal to its height. So the projection of $b$ moves faster than that of $c$, and for one direction (dotted) they coincide.}
\label{fig:intro}
\end{figure}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
lower bound & source & barriers & status \\ \midrule
$\pi$ & Jones 1964 \cite{Jones} & & journal \\
more than $\pi$ & Kawamura et al.\ 2019 \cite{KMOP} & rectifiable & journal \\
$\pi+1.076\cdot10^{-6}$ & Kiderlen, Pausinger 2026 \cite{KP} & rectifiable & journal \\
$\pi+8.445\cdot10^{-6}$ & Nowicki 2026 \cite{Now} & rectifiable & preprint \\
$\pi+8.94\cdot10^{-5}$ & Tanaka, December 2026 \cite{Tanaka} & countable unions of curves & Lean, registered \\
$3.22$ & this paper & arbitrary & certificate \\ \bottomrule
\end{tabular}
\caption{Lower bounds for the length of a barrier of the unit disc; $\pi=3.14159\ldots$. The improvement in \cite[Theorem 3]{KMOP} is a positive number that is not computed there; it is proved for every convex set that is not a triangle. ``Registered'' means registered with the Palomar registry of Lean proofs. ``Certificate'' means that the proof depends on a computation for which data and programs are available. The results of other authors were not checked for this paper.}
\label{tab:bounds}
\end{table}

\begin{theorem}\label{thm:main}
Every barrier $B\subset\R^2$ of the unit disc satisfies $|B|\ge3.22$.
\end{theorem}

\paragraph{Structure of the proof.}
\begin{enumerate}
\item It is enough to consider finite families of segments whose projections cover the projections of $D$ up to a small error (Section~\ref{sec:red}).
\item In a fixed direction the overlap of the projections is at most the total length of the projections minus the length of the projection of $D$. We estimate it from below. If two parts of the family have different heights, their projections move against each other when the direction changes (Figure~\ref{fig:intro}, right). Proposition~\ref{prop:star} bounds the amount of pairs that change places by the overlap during the motion.
\item We average over all rotations. This gives an inequality $\iint P(b,b')\,d\nu\,d\nu\le0$ for the arclength measure $\nu$ of the family, where $P$ is an explicit function of two elements and errors that tend to zero are neglected (Section~\ref{sec:avg}).
\item The projections must cover the projection of $D$ in every direction. These conditions are linear in $\nu$. We multiply them with nonnegative functions of a second element of the family and subtract them. The result is a function $\Phi(b,b')$ of two elements. If $\Phi$ is bounded below by a positive constant, no barrier is shorter than $3.22$ (Section~\ref{sec:cover}).
\item The multipliers are given by a table (Section~\ref{sec:cert}). For the lower bound of $\Phi$ the directions are reduced to finitely many (Section~\ref{sec:dir}). The remaining inequalities are checked by programs (Section~\ref{sec:comp}).
\end{enumerate}
Section~\ref{sec:prior} describes the relation to earlier work, and Section~\ref{sec:ai} the use of AI.

\section{Reduction to finite families of segments}\label{sec:red}

A \emph{family} $F$ is a finite collection of closed segments of positive length, in which segments may be repeated. $|F|$ is the sum of the lengths, and $\bigcup F$ is the union of the segments. Let $e_\theta=(\cos\theta,\sin\theta)$ and $\pi_\theta(z)=z\cdot e_\theta$, and let $\Leb$ be Lebesgue measure on the line. The \emph{deficit} of $F$ is
\[
d(F)=\sup_\theta\,\Leb\bigl(\pi_\theta(D)\setminus\pi_\theta(\textstyle\bigcup F)\bigr).
\]
This section follows \cite[Section 2]{Kid}, where the same is done for the square.

\begin{lemma}[Kiderlen {\cite[Lemma 2]{Kid}}]\label{lem:red}
Let $B$ be a barrier of $D$ with $|B|<\infty$. For every $\eps>0$ there is a family $F$ with $|F|\le|B|+\eps$ and $d(F)\le\eps$.
\end{lemma}

\begin{proof}
We repeat the proof from~\cite{Kid}, which is formulated there for the square and uses only that the projections of the convex set are intervals. There is a Borel set $B'\supset B$ with $|B'|=|B|$ \cite[Theorems 4.2 and 4.4]{Mattila}, and $B'$ is also a barrier. Write $B'=S\cup S'$ with disjoint Borel sets, where $S$ is countably $1$-rectifiable and $S'$ is purely $1$-unrectifiable \cite[Theorem 15.6]{Mattila}. By the projection theorem of Besicovitch and Federer \cite[Theorem 18.1]{Mattila}, $\Leb(\pi_\theta(S'))=0$ for almost every $\theta$. Hence $\Leb(\pi_\theta(D)\setminus\pi_\theta(S))=0$ for almost every $\theta$. Up to a null set, whose projections are null sets, $S$ is covered by countably many injective compact $C^1$ arcs $\Gamma_1,\Gamma_2,\dots$ \cite[3.2.29]{Federer}. Assign each point of $S$ to the first arc that contains it. In the arclength parameters of the arcs, the assigned sets have total measure at most $|B|$. Cover them by countably many closed parameter intervals of total length at most $|B|+\eps$, and keep only finitely many of these intervals, so that the others have total length less than $\eps/2$. The omitted arcs contribute less than $\eps/2$ to the projection in every direction. Replace each of the remaining arcs by an inscribed polygon with the same end points. This does not increase the length. The projection of an arc and that of its polygon are intervals, and if the polygons are fine enough, the end points of the two intervals differ by as little as we like, uniformly in $\theta$. So this step costs at most $\eps/2$ in every direction. Let $F$ consist of the edges of the polygons. Then $|F|\le|B|+\eps$ and $\Leb(\pi_\theta(D)\setminus\pi_\theta(\bigcup F))\le\eps$ for almost every $\theta$. For a finite family the left-hand side is a continuous function of $\theta$, so the inequality holds for every $\theta$.
\end{proof}

\begin{corollary}[Kiderlen {\cite[Section 2]{Kid}}]\label{cor:red}
Let $m>0$. If there is an $\eps_0>0$ such that $d(F)\ge\eps_0$ for every family $F$ with $|F|=m$, then $|B|\ge m$ for every barrier $B$ of $D$.
\end{corollary}

\begin{proof}
Suppose that $|B|<m$, take $0<\eps<\min(\eps_0,m-|B|)$ and the family $F$ of Lemma~\ref{lem:red}, and add a segment of length $m-|F|>0$. The deficit does not increase, so there is a family of length $m$ with deficit less than $\eps_0$.
\end{proof}

\section{A star inequality for one direction}\label{sec:one}

Let $F$ be a family, and project the plane linearly to a line. Segments that are mapped to a point play no role in this section. Let $n(p)$ be the number of segments of $F$ whose projections contain the point $p$; we say that these segments lie over $p$. Put $E=\int(n-1)^+dp$. Let $C$ (the \emph{centre}) and $R$ (the \emph{leaves}) be disjoint subfamilies of $F$, and let $N(p)$ and $r(p)$ be the numbers of their segments over $p$. Then $n\ge N+r$. Every segment $s$ of $C$ has a weight $\omega_s\in[0,1]$. Put $g(p)=\sum_s\omega_s\le N(p)$, where the sum runs over the segments of $C$ over $p$, and
\[
Y(p)=\max_{z\le p}\int_z^p(g-1)\,dx\ge0,\qquad f(p)=\begin{cases}1&\text{if }Y(p)>0,\\ \min(1,g(p))&\text{if }Y(p)=0.\end{cases}
\]
$Y$ is the length of a queue with arrival rate $g$ and service rate $1$. It is a Lipschitz function, and
\begin{equation}\label{eq:queue}
Y'=g-f\quad\text{almost everywhere.}
\end{equation}
Indeed, $Y'=g-1$ where $Y>0$. Almost everywhere on $\{Y=0\}$ we have $Y'=0$ and $g\le1$, because otherwise the integral over a short interval to the left of $p$ would be positive. The function $f$ is the density that is obtained if mass with the density $g$ is pushed to the right until its density is at most $1$. This is the packing of Kiderlen \cite[Section 4.1]{Kid}. For finitely many intervals of equal length it occurs in the proof of \cite[Lemma 8 of the arXiv version]{KMOP}.

\begin{lemma}\label{lem:one}
\textup{(i)} $\int r f\,dp\le E$. \quad \textup{(ii)} $\int r\,Y\,dp\le\frac12E^2$.
\end{lemma}

\begin{proof}
(i) If $N=0$ and $Y=0$, then $f=0$. Since $r\le1+(r-1)^+$, we get
\[
\int rf\le\int_{N\ge1}r+\Leb\{N=0,\,Y>0\}+\int_{N=0}(r-1)^+ .
\]
From $0\le Y(\infty)=\int(g-f)$ we get $\Leb\{N=0,\,Y>0\}\le\int_{N\ge1}(g-f)\le\int_{N\ge1}(N-1)$. The last step holds because $g-f=0$ or $f=1$. Together, $\int rf\le\int_{N\ge1}(N-1+r)+\int_{N=0}(r-1)^+\le\int(n-1)^+=E$.

(ii) Let $Z(p)=\int_{-\infty}^p(n-1)^+$. By \eqref{eq:queue}, $Y'\le(N-1)^+\le Z'$, so $0\le Y\le Z$. We show $\frac12(Z^2-Y^2)'\ge rY$ almost everywhere. If $N\ge1$, then $ZZ'-YY'\ge Z(N-1+r)-Y(N-1)\ge Zr\ge Yr$. If $N=0$ and $Y>0$, then $Y'=-1$ and $ZZ'-YY'\ge Z(r-1)^++Y\ge Yr$. If $N=0$ and $Y=0$, then $YY'=0$ and $ZZ'\ge0=rY$. Integration gives $\int rY\le\frac12Z(\infty)^2=\frac12E^2$.
\end{proof}

\section{A star inequality for moving directions}\label{sec:move}

Fix an orthonormal basis $(e,e^\perp)$ of $\R^2$. For a point $z$ put $u(z)=z\cdot e$ and $v(z)=z\cdot e^\perp$; we call $v(z)$ the \emph{height} of $z$. For a real number $k$ let
\[
p_k(z)=u(z)+k\,v(z),\qquad a_k(\tau)=|\tau\cdot(e+ke^\perp)| .
\]
The number $a_k(\tau)$ is the \emph{amplitude} of the unit vector $\tau$. Let $F$ be a family. The arclength measures of its segments add up to a measure $\nu=\nu_F$ of total mass $|F|$ on the set of all pairs $b=(z,\tau)$, where $z$ is a point and $\tau$ a unit vector; $\tau$ and $-\tau$ are identified. Such a pair is called an \emph{element}. Let $n_k(p)$ be the number of segments of $F$ that meet the line $\{p_k=p\}$, and
\[
E(k)=\int_\R(n_k-1)^+dp .
\]
Then $\int\chi(p)\,n_k(p)\,dp=\int\chi(p_k(z))\,a_k(\tau)\,d\nu$ for every Borel function $\chi\ge0$. We may cut the segments of $F$ into finitely many pieces; this does not change $\nu$, and it changes $n_k$ only at finitely many points.

Fix numbers $k_0<k_1$ and $h<0\le t_0$ and a positive smooth function $\lambda$ on $[k_0,k_1]$. After cutting, let $C$ and $R$ be disjoint subfamilies of $F$ such that the heights of all points of $C$ lie in $[h,0]$ and the heights of all points of $R$ are at least $0$. A segment that lies entirely at height $0$ is not allowed in $C$. If $b\in R$ and $c\in C$ are points with $v(b)>v(c)$, then there is exactly one real number $k=k^*(b,c)$ with $p_k(b)=p_k(c)$. We write $a_k(b)$ and $a_k(c)$ for the amplitudes of the segments that contain $b$ and $c$, and we define the \emph{frozen amplitudes}
\begin{equation}\label{eq:frozen}
\at_k(c)=\min_{k\le k'\le k_1}a_{k'}(c),\qquad \At_k(b)=\min_{k\le k'\le k_1}\lambda(k')\,a_{k'}(b).
\end{equation}
Both are nondecreasing in $k$.

\begin{proposition}\label{prop:star}
With $k^*=k^*(b,c)$,
\[
\int_R\int_C\one[k_0\le k^*\le k_1]\,\frac{\At_{k^*}(b)\,\at_{k^*}(c)}{\max(v(b),t_0)-h}\,ds_c\,ds_b\ \le\ \int_{k_0}^{k_1}\lambda(k)E(k)\,dk+\frac{\lambda(k_1)E(k_1)^2}{2(t_0-h)} .
\]
(The pairs with $v(b)=v(c)$ form a null set and are omitted.)
\end{proposition}

\begin{proof}
We regard $k$ as the time. At time $k$ give a segment $s$ of $C$ the weight $\omega_s(k)=\at_k(s)/a_k(s)\in[0,1]$, and $\omega_s(k)=0$ if $a_k(s)=0$. Let $g_k,f_k,Y_k$ be the functions of Section~\ref{sec:one} for these weights, and $G_k(p)=\int_{-\infty}^pg_k$. The projected mass of $s$ is $\at_k(s)|s|$, so $G_k(p)$ is continuous in $(k,p)$.

\emph{One point of a leaf.} Fix a point $b$ of $R$ that is neither an end point of its segment nor equal to an end point of a segment of $C$. This excludes only finitely many points. Let
\[
y(k)=Y_k(p_k(b)),\qquad X(k)=\int_C\one[k_0\le k^*(b,c)\le k]\,\at_{k^*}(c)\,ds_c .
\]
If the line through a segment $s$ of $C$ contains $b$, then $k^*$ is constant on $s$ and the amplitude vanishes at this time, so $s$ does not contribute. On every other segment $s$, the point $c_s(k)\in s$ with the same projection as $b$ moves with the speed $(v(b)-v(c_s(k)))/a_k(s)$. So $X$ is absolutely continuous and
\[
X'(k)=\sum_s\omega_s(k)\,\bigl(v(b)-v(c_s(k))\bigr),
\]
where the sum runs over the segments $s$ of $C$ over $p_k(b)$. We claim that for almost every $k$
\begin{equation}\label{eq:pointwise}
X'(k)\le y'(k)+(v(b)-h)\,f_k(p_k(b)).
\end{equation}

Remove finitely many values of $k$, such that between them the order of the projections of $b$ and of the end points of $C$ does not change and the functions $\at_k(s)$ are smooth. On such an interval $y(k)$ is the maximum of finitely many smooth functions
\[
G_k(p_k(b))-G_k(z)-(p_k(b)-z),
\]
where $z$ is $p_k(b)$ or the projection of an end point of $C$ to the left of $p_k(b)$, because $z\mapsto G_k(z)-z$ is affine between these points. For almost every $k$ the derivative $y'(k)$ is equal to the derivative of every one of these functions that attains the maximum at $k$.

\emph{Case $y(k)=0$.} The maximum is attained at $z=p_k(b)$, hence $y'(k)=0$. The density $g_k$ immediately to the left of $p_k(b)$ is at most $1$, since otherwise the maximum would be positive. No end point of $C$ is projected to $p_k(b)$, so $g_k$ is constant near $p_k(b)$ and $g_k(p_k(b))=f_k(p_k(b))\le1$. Since $v(c_s)\ge h$, we get $X'\le g_k(p_k(b))(v(b)-h)$, which is \eqref{eq:pointwise}.

\emph{Case $y(k)>0$.} Then $f_k(p_k(b))=1$. Let $z^*=p_k(q)$ be the leftmost point at which the maximum is attained; $q$ is an end point of a segment of $C$ and $z^*<p_k(b)$. The mass on $[z^*,p_k(b)]$ changes in three ways: mass enters at $b$ with the rate $X'(k)$; the amplitudes change, which gives a nonnegative contribution because $\at_k$ is nondecreasing; and mass leaves through $z^*$ with the rate $\sum_s\omega_s(v(q)-v_s)$, where the sum runs over the segments $s$ of $C$ whose projections contain $z^*$ in the interior, and $v_s$ is the height of the point of $s$ over $z^*$. Hence
\[
y'(k)\ge X'(k)-\sum_s\omega_s(v(q)-v_s)-(v(b)-v(q)).
\]
Since $z^*$ is the leftmost maximum point, the density immediately to the left of $z^*$ is at most $1$, so the sum of the weights of the segments that cross $z^*$ is at most $1$. With $v_s\ge h$ and $v(q)\ge h$ the sum over $s$ is at most $v(q)-h$. This gives \eqref{eq:pointwise}.

\emph{Integration.} Let $g_b=1/(\max(v(b),t_0)-h)$. Then $g_b(v(b)-h)\le1$ and $g_b\le1/(t_0-h)$. Multiply \eqref{eq:pointwise} by $g_b\At_k(b)\ge0$ and integrate over $k$. The function $y$ is continuous because $G_k(p)$ is continuous in $(k,p)$, and its derivative is bounded between the removed values of $k$. So $y$ is Lipschitz. The function $\At_k(b)$ is Lipschitz and nondecreasing, and $y\ge0$, so $\int\At_k(b)\,y'(k)\,dk\le\At_{k_1}(b)\,y(k_1)$. Therefore
\[
g_b\int_{k_0}^{k_1}\At_k(b)\,X'(k)\,dk\le g_b\,\At_{k_1}(b)\,y(k_1)+\int_{k_0}^{k_1}\At_k(b)\,f_k(p_k(b))\,dk .
\]
Now integrate over $b\in R$. The left-hand side becomes the left-hand side of the proposition. Let $r_k$ be the function $r$ of Section~\ref{sec:one}. Since $\At_k(b)\le\lambda(k)a_k(b)$, the last term gives at most $\int\lambda(k)\int r_kf_k\,dp\,dk\le\int\lambda(k)E(k)\,dk$ by Lemma~\ref{lem:one}(i), and the first term on the right gives at most $\frac{\lambda(k_1)}{t_0-h}\int r_{k_1}Y_{k_1}\,dp\le\frac{\lambda(k_1)}{2(t_0-h)}E(k_1)^2$ by Lemma~\ref{lem:one}(ii).
\end{proof}

\section{Averaging over rotations}\label{sec:avg}

The number $p_k(z)$ is the scalar product of $z$ with a vector of length $\sqrt{1+k^2}$, and $p_k(D)$ is an interval of length $2\sqrt{1+k^2}$. Hence
\begin{equation}\label{eq:excess}
0\le E(k)=\int n_k\,dp-\Leb\{n_k\ge1\}\le e(k)+\sqrt{1+k^2}\,d(F),\qquad e(k)=\int a_k\,d\nu-2\sqrt{1+k^2}.
\end{equation}

Let $m>0$ and $|F|=m$. In addition to $k_0,k_1,h,t_0$ we fix $r_C\le-h$ and $r_R>0$, and from now on
\[
\lambda(k)=e^{\gamma k},\qquad\gamma\ge0 .
\]
We apply Proposition~\ref{prop:star} to the bases with $e=e_\varphi$, $0\le\varphi<2\pi$, and to both choices of the sign of $e^\perp$. The centre consists of all elements with $|z|\le r_C$ and negative height, and the leaves of all elements with $|z|\le r_R$ and nonnegative height. Before that we cut the segments at the circles $|z|=r_C$ and $|z|=r_R$ and at the line of height $0$. The condition $v\ge h$ for the centre is satisfied because $|z|\le-h$. Then we take the average over $\varphi$ and over the two signs.

For a unit vector $\tau$ the average of $a_k(\tau)$ is $\frac2\pi\sqrt{1+k^2}$. So the average of $\int\lambda(k)e(k)\,dk$ is
\[
\int_{k_0}^{k_1}\lambda(k)\Bigl[\frac2\pi m-2\Bigr]\sqrt{1+k^2}\,dk=S\Bigl(\frac m\pi-1\Bigr),\qquad S=2\int_{k_0}^{k_1}\lambda(k)\sqrt{1+k^2}\,dk ,
\]
which does not depend on $F$. For two unit vectors $\tau,\tau'$ let $c_2(\tau,\tau')$ be the average of $|\tau\cdot e_\varphi||\tau'\cdot e_\varphi|$ over $\varphi$. If $\gamma_0\in[0,\frac\pi2]$ is the angle between the lines spanned by $\tau$ and $\tau'$, then
\[
c_2(\tau,\tau')=\frac1\pi\Bigl(\sin\gamma_0+\bigl(\tfrac\pi2-\gamma_0\bigr)\cos\gamma_0\Bigr),
\]
and the average of $e(k_1)^2$ is $(1+k_1^2)\iint\bigl[c_2(\tau,\tau')-\frac8{\pi m}+\frac4{m^2}\bigr]d\nu(b)\,d\nu(b')$, because $\iint d\nu\,d\nu=m^2$. The average of the left-hand side is written as $\frac12\iint\overline K(b,b')\,d\nu(b)\,d\nu(b')$ with a symmetric function $\overline K\ge0$. If we multiply by a number $\rho>0$, we get the following inequality.

\begin{proposition}\label{prop:quad}
There is a number $C(m)$, which depends only on $m$ and the constants above, such that for every family $F$ with $|F|=m$
\[
\iint P(b,b')\,d\nu(b)\,d\nu(b')\le C(m)\,d(F),
\]
\[
P(b,b')=\tfrac12\rho\overline K(b,b')-\rho S\Bigl(\frac1{\pi m}-\frac1{m^2}\Bigr)-\tfrac12\rho G\Bigl[c_2(\tau,\tau')-\frac8{\pi m}+\frac4{m^2}\Bigr],\qquad G=\frac{\lambda(k_1)(1+k_1^2)}{t_0-h}.
\]
\end{proposition}

\begin{proof}
It remains to consider the terms with $d(F)$. By \eqref{eq:excess}, $0\le e(k)+\sqrt{1+k^2}\,d(F)$, so $E(k_1)^2\le(e(k_1)+\sqrt{1+k_1^2}\,d(F))^2$. If we expand the square, the terms with $d(F)$ are at most a constant times $d(F)$, because $|e(k)|\le(m+2)\sqrt{1+k^2}$ and $d(F)\le2$.
\end{proof}

\paragraph{The kernel.} Let $z\ne z'$, let $w$ be the unit vector in the direction of $z-z'$, and let $R_\alpha$ be the rotation by the angle $\alpha$. We write $x\times y=x_1y_2-x_2y_1$ and $T_i=\arctan k_i$. Suppose that $b=(z,\tau)$ is a leaf and $b'=(z',\tau')$ belongs to the centre, and that $p_k(z)=p_k(z')$ with $k=\tan t$. If the basis is positively oriented, this means $e^\perp=R_{-t}w$. So for given elements the meeting time $t$ determines the basis, and $|d\varphi|=dt$. The amplitude of $\tau$ at the time $\tan t'$ is $|\tau\times R_{t'-t}w|/\cos t'$. The function $a_{k'}(\tau)$ is the absolute value of an affine function of $k'$, and $\lambda(k')a_{k'}(\tau)$ is log-concave on every interval on which this function has no zero. Therefore the minima in \eqref{eq:frozen} are attained at $k'=k$ or $k'=k_1$, or they are $0$. For $\sigma=\pm1$ (the orientation of the basis) put
\begin{align*}
\At^\sigma(\tau;t)&=\min\Bigl(\frac{\lambda(\tan t)\,|\tau\times w|}{\cos t},\ \frac{\lambda(k_1)\,|\tau\times R_{\sigma(T_1-t)}w|}{\cos T_1}\Bigr),\\
\at^\sigma(\tau;t)&=\min\Bigl(\frac{|\tau\times w|}{\cos t},\ \frac{|\tau\times R_{\sigma(T_1-t)}w|}{\cos T_1}\Bigr)
\end{align*}
if $\tau\times w$ and $\tau\times R_{\sigma(T_1-t)}w$ do not have opposite signs, and $0$ otherwise. Let
\begin{equation}\label{eq:kappa}
\kappa_\sigma(b,b')=\int_{T_0}^{T_1}\one\bigl[z\cdot R_{-\sigma t}w\ge0>z'\cdot R_{-\sigma t}w\bigr]\,\frac{\At^\sigma(\tau;t)\,\at^\sigma(\tau';t)}{\max(z\cdot R_{-\sigma t}w,\,t_0)-h}\,dt
\end{equation}
if $|z|\le r_R$ and $|z'|\le r_C$, and $\kappa_\sigma(b,b')=0$ otherwise. For $\kappa_\sigma(b',b)$ the vector $w$ is replaced by $-w$. The average over $\varphi$ and over the two signs is $\frac1{4\pi}\sum_\sigma\int d\varphi$, and $|d\varphi|=dt$. So
\begin{equation}\label{eq:K}
\overline K(b,b')=\frac1{4\pi}\sum_{\sigma=\pm1}\bigl(\kappa_\sigma(b,b')+\kappa_\sigma(b',b)\bigr).
\end{equation}

\section{Covering conditions and certificates}\label{sec:cover}

If $|p|\le1$, the line $\{z\cdot e_\theta=p\}$ meets $D$. So for every bounded Borel function $V\ge0$ on the line
\begin{equation}\label{eq:cover}
\int V(z\cdot e_\theta)\,|\tau\cdot e_\theta|\,d\nu=\int V(p)\,n(p)\,dp\ge\int_{-1}^1V(p)\,dp-\|V\|_\infty\,d(F),
\end{equation}
where $n(p)$ is the number of segments of $F$ that meet this line. This is the inequality \cite[(4)]{Kid}; the error term is also given there, in Section 6.

Let $N_T$ be a positive integer. For an element $b=(z,\tau)$ let $\varphi_b$ be the polar angle of $z$ and $\theta_l=\varphi_b+(l+\frac12)\pi/N_T$ for $0\le l<N_T$. Let $V_l(b;\cdot)\ge0$ be functions on the line, bounded and Borel measurable in all variables, and put
\[
M(b,b')=\frac\pi{N_T}\sum_l\Bigl[V_l(b;z'\cdot e_{\theta_l})\,|\tau'\cdot e_{\theta_l}|-\frac1m\int_{-1}^1V_l(b;p)\,dp\Bigr].
\]

\begin{proposition}\label{prop:cert}
Suppose that there is a $\kappa>0$ such that
\[
\Phi(b,b'):=P(b,b')-\tfrac12M(b,b')-\tfrac12M(b',b)\ge\kappa
\]
for all pairs of elements outside a set that is a null set for $\nu_F\otimes\nu_F$ for every family $F$. Then every barrier of $D$ has length at least $m$.
\end{proposition}

\begin{proof}
Let $|F|=m$. For fixed $b$, \eqref{eq:cover} gives $\int M(b,b')\,d\nu(b')\ge-\pi\sup V\,d(F)$. Hence $\iint M\,d\nu\,d\nu\ge-C'd(F)$ with $C'=\pi m\sup V$. Together with Proposition~\ref{prop:quad} we get $\kappa m^2\le\iint\Phi\,d\nu\,d\nu\le(C(m)+C')\,d(F)$. So $d(F)$ is at least a positive number that does not depend on $F$, and Corollary~\ref{cor:red} applies.
\end{proof}

\section{The certificate}\label{sec:cert}

The certificate consists of the constants
\begin{equation}\label{eq:const}
\begin{gathered}
m=3.22,\quad k_0=-0.26,\quad k_1=0.25,\quad\gamma=0.65,\quad h=-1.1,\quad t_0=0.6,\\
r_C=1.1,\quad r_R=1.3,\quad\rho=6.086604908,\quad N_T=36,
\end{gathered}
\end{equation}
and a table of $24\cdot13\cdot36\cdot41=460\,512$ numbers $V[n][j][l][q]\ge0$. All these numbers are stored as binary floating-point numbers and are used exactly as they are stored. The stored value of $m$ is larger than $3.22$ by about $2\cdot10^{-16}$, so the bound of Theorem~\ref{thm:main} follows. Appendix~\ref{app:format} describes the file.

The table defines functions $V_l(b;p)$ in the following way. Let $b=(z,\tau)$, let $r=|z|$, and let the direction angle of $\tau$ be $\varphi_b+\beta$, where $\beta$ is only defined modulo $\pi$.
\begin{itemize}
\item \emph{Position.} The index $n$ belongs to one of the radii
\[
\begin{gathered}
0,\ .15,\ .3,\ .45,\ .6,\ .7,\ .78,\ .84,\ .89,\ .93,\ .965,\ 1,\ 1.05,\\
1.1,\ 1.10001,\ 1.14,\ 1.2,\ 1.3,\ 1.5,\ 1.75,\ 2.1,\ 2.7,\ 3.7,\ 6 .
\end{gathered}
\]
We interpolate linearly in $r$ between neighbouring radii. The two radii $1.1$ and $1.10001$ describe a jump at $r_C=1.1$: for $1.1<r\le1.10001$ we take the values at $1.10001$. For $r\ge6$ we take the values at $6$.
\item \emph{Direction.} The index $j$ belongs to $\beta=\alpha_j=j\pi/24$, $0\le j\le12$. The rows for $12<j<24$ are defined by reflection, $V[n][24-j][l][q]=V[n][j][35-l][40-q]$, and the row $24$ is the row $0$ again. The rows $j=0$ and $j=12$ are their own reflections: the certificate satisfies $V[n][j][l][q]=V[n][j][35-l][40-q]$ for $j\in\{0,12\}$. If $\beta$ lies between $\alpha_j$ and $\alpha_{j+1}$ and $\tau=w_1\tau_{\alpha_j}+w_2\tau_{\alpha_{j+1}}$ with $w_1,w_2\ge0$, where $\tau_\alpha$ is the unit vector with the direction angle $\varphi_b+\alpha$, then we take $w_1$ times the value for $j$ plus $w_2$ times the value for $j+1$.
\item \emph{Line.} The index $q$ belongs to the knot $p_q=-1+q/20$. We interpolate linearly between the knots. For $1\le|p|\le1.05$ the function decreases linearly to $0$, and for $|p|\ge1.05$ it is $0$.
\end{itemize}

\paragraph{Symmetry.} These functions are invariant under rotations about the origin, so $\Phi(b,b')$ depends only on $r=|z|$, $s=|z'|$, $\Delta=\varphi_{b'}-\varphi_b$ and the angles $\beta,\beta'$ of $\tau$ and $\tau'$. Since $\Phi(b,b')=\Phi(b',b)$, we may assume $r\le s$. A reflection maps $(\Delta,\beta,\beta')$ to $(-\Delta,-\beta,-\beta')$. It exchanges the two orientations in \eqref{eq:K}, so it does not change $P$. By the rule for the reflected rows and the symmetry of the rows $0$ and $12$ it does not change $M$ either. So we may assume $0\le\Delta\le\pi$.

\begin{remark}\label{rem:sym}
The symmetry of the rows $0$ and $12$ is essential. The first certificate that was found in this project, for the value $3.19$, did not satisfy it. Two programs that both used the reduction to $\Delta\ge0$ accepted it, although $\Phi<0$ for some pairs with $\Delta<0$. The programs now reject a table without this symmetry.
\end{remark}

\section{Reduction to finitely many directions}\label{sec:dir}

Let $\delta=\pi/72$. For an element with the polar angle $\varphi_b$ let $\tau_i$ be the unit vector with the direction angle $\varphi_b+i\delta$, $0\le i\le72$; $\tau_{72}=-\tau_0$ belongs to the same line as $\tau_0$. We call the cone between $\tau_i$ and $\tau_{i+1}$ a \emph{sector}. Every sector lies between two neighbouring directions $\alpha_j$ of the table. If $\tau=u_1\tau_i+u_2\tau_{i+1}$ with $u_1,u_2\ge0$ is a unit vector, then
\begin{equation}\label{eq:sum}
1\le u_1+u_2\le\frac1{\cos(\delta/2)}.
\end{equation}

We extend all terms of $\Phi$ to vectors $\tau,\tau'$ of arbitrary length such that they are positively homogeneous of degree $1$ in each of them. With
\[
K=\tfrac12\rho\overline K\ge0,\quad A_2=\tfrac12\rho G,\quad\kappa_0=-\rho S\Bigl(\frac1{\pi m}-\frac1{m^2}\Bigr)+A_2\Bigl(\frac8{\pi m}-\frac4{m^2}\Bigr)
\]
we have $\Phi=K+R$, where
\[
R(\tau,\tau')=\kappa_0|\tau||\tau'|-A_2c_2(\tau,\tau')-\tfrac12M(b,b')-\tfrac12M(b',b);
\]
in $M(b,b')$ the integral of $V_l$ gets the factor $|\tau'|$. Let $\hat e_l=e_{\theta_l}$ be the test directions of $b$ and $\hat e'_l$ those of $b'$. For two indices $i,j$ put
\begin{multline*}
\Rf(i,j)=\kappa_0^*-A_2c_2(\tau_i,\tau'_j)-\frac\pi{72}\sum_l\bigl[V_l(\tau_i;z'\cdot\hat e_l)\,|\tau'_j\cdot\hat e_l|+V_l(\tau'_j;z\cdot\hat e'_l)\,|\tau_i\cdot\hat e'_l|\bigr]\\
+\frac{\cos(\delta/2)}{2m}\cdot\frac\pi{36}\sum_l\Bigl[\int_{-1}^1V_l(\tau_i;p)\,dp+\int_{-1}^1V_l(\tau'_j;p)\,dp\Bigr],
\end{multline*}
where $V_l(\tau_i;\cdot)$ belongs to the element $(z,\tau_i)$ and $V_l(\tau'_j;\cdot)$ to $(z',\tau'_j)$, and $\kappa_0^*=\kappa_0\cos^2(\delta/2)$ if $\kappa_0>0$ and $\kappa_0^*=\kappa_0$ otherwise. Finally let
\[
e_K=\frac\rho{4\pi}L_1C_1W_0\delta^2,\quad L_1\ge\sup_{T_0\le t\le T_1}\frac{\lambda(\tan t)}{\cos t},\quad C_1\ge\sup_{T_0\le t\le T_1}\frac1{\cos t},\quad W_0=\frac1{t_0-h}.
\]

\begin{lemma}\label{lem:dir}
Let $z\ne z'$, let $w$ be the unit vector in the direction of $z-z'$, let $T_1-T_0<\frac\pi2$ and $\kappa>0$. Suppose that $\Rf(i,j)\ge\kappa$ for all $i,j$, or that the following two conditions hold.
\begin{description}[leftmargin=3.2em,style=nextline,font=\normalfont]
\item[(D1)] For all $i,j$ we have $\Rf(i,j)\ge\kappa$ or $\Rf(i,j)+K(\tau_i,\tau'_j)-e_K\ge\kappa$.
\item[(D2)] If $w$ or $-w$ is equal to $v_1\tau_i+v_2\tau_{i+1}$ with $v_1,v_2\ge0$, then $v_1\Rf(i,j)+v_2\Rf(i+1,j)\ge\kappa$ for all $j$. The same holds with the two elements exchanged.
\end{description}
Then $\Phi\ge\kappa$ for all unit vectors $\tau,\tau'$.
\end{lemma}

\begin{proof}
\emph{The part $R$.} On a sector $V_l(\tau;\cdot)$ is a linear function of $\tau$, and $|\tau'\cdot\hat e_l|$, $|\tau\cdot\hat e'_l|$ and $c_2$ are sublinear in each variable. If $\tau=x_1\tau_i+x_2\tau_{i+1}$ and $\tau'=x'_1\tau'_j+x'_2\tau'_{j+1}$ are unit vectors, then $1\ge\cos(\delta/2)\sum x_a$ and $1\le\sum x_a$ by \eqref{eq:sum}, and therefore
\begin{equation}\label{eq:Rlow}
R(\tau,\tau')\ge\sum_{a,b}x_ax'_b\,\Rf(\tau_a,\tau'_b).
\end{equation}
If $\Rf(i,j)\ge\kappa$ for all $i,j$, then $R\ge\kappa$ and $\Phi\ge\kappa$, since $K\ge0$.

\emph{Decomposition.} Now assume (D1) and (D2). If $w$ or $-w$ lies in the interior of the sector of $\tau$, we divide the sector at this vector and keep the part that contains $\tau$. Let $e_1,e_2$ be the two unit vectors that span the sector or its part, and $\tau=u_1e_1+u_2e_2$. In the same way let $\tau'=u'_1e'_1+u'_2e'_2$. If one of these vectors is $\pm w=v_1\tau_i+v_2\tau_{i+1}$, we put $\Rf(\pm w,\cdot)=v_1\Rf(i,\cdot)+v_2\Rf(i+1,\cdot)$. The right-hand side of \eqref{eq:Rlow} is bilinear, so $R(\tau,\tau')\ge\sum_{a,b}u_au'_b\Rf(e_a,e'_b)$. Also $\sum u_a\ge1$ and $\sum u'_b\ge1$.

\emph{The part $K$.} We show that for every set $\Sigma$ of pairs $(a,b)\in\{1,2\}^2$
\begin{equation}\label{eq:Klow}
K(\tau,\tau')\ge\sum_{(a,b)\in\Sigma}u_au'_b\,[K(e_a,e'_b)-e_K].
\end{equation}
Consider one of the four integrals in \eqref{eq:K} and fix $t$. Let $y=R_{\sigma(T_1-t)}w$. The amplitude of the leaf is given by two linear functions $f(\tau)=\tau\times w$ and $f'(\tau)=\tau\times y$: it is $\min(\alpha|f|,\alpha'|f'|)$ with $\alpha,\alpha'\le L_1$ if $f$ and $f'$ do not have opposite signs, and $0$ otherwise. The amplitude of the centre has the same form with the bound $C_1$. The function $f$ does not change its sign on the cone spanned by $e_1,e_2$, because $\pm w$ is not in the interior.
\begin{enumerate}[label=(\alph*)]
\item If $\pm y$ is not in the interior either, then $f'$ does not change its sign. So on this cone the amplitude $\At$ is the minimum of two nonnegative linear functions, or it is identically $0$. It is positively homogeneous and concave, and $\At(\tau)\ge u_1\At(e_1)+u_2\At(e_2)$.
\item If $y$ or $-y$ is in the interior, then $f$ and $f'$ have opposite signs at one of the two vectors, say at $e_2$, or one of them is $0$ there. So $\At(e_2)=0$, and $\At(e_1)\le\alpha'|f'(e_1)|\le L_1\sin\angle(e_1,y)$.
\end{enumerate}
In the case (b) let $\lambda_a(t)=L_1\sin\angle(e_a,\pm y)$, and in the case (a) let $\lambda_a(t)=0$. Define $\lambda'_b(t)$ for the centre in the same way with $C_1$ in place of $L_1$. Then for every $\Sigma$
\begin{equation}\label{eq:twoamp}
\sum_\Sigma u_au'_b\At(e_a)\at(e'_b)\le\At(\tau)\at(\tau')+\sum_\Sigma u_au'_b\,[C_1\lambda_a+L_1\lambda'_b].
\end{equation}
To see this, note first that $\sum_{b\in\mathcal B}u'_b\at(e'_b)\le\at(\tau')+\sum_{b\in\mathcal B}u'_b\lambda'_b$ for every $\mathcal B\subset\{1,2\}$: in the case (a) by concavity, in the case (b) because at most one term is not $0$ and it is at most $u'_b\lambda'_b$. Let $\Sigma_a=\{b:(a,b)\in\Sigma\}$. If the leaf is in the case (a), the left-hand side of \eqref{eq:twoamp} is at most $\sum_au_a\At(e_a)\bigl[\at(\tau')+\sum_{b\in\Sigma_a}u'_b\lambda'_b\bigr]\le\At(\tau)\at(\tau')+L_1\sum_\Sigma u_au'_b\lambda'_b$. If the leaf is in the case (b), only one value of $a$ contributes, and the left-hand side is at most $u_a\lambda_a\sum_{b\in\Sigma_a}u'_bC_1$.

When $t$ runs through $[T_0,T_1]$, the vector $y$ rotates with speed $1$. For $\sigma=1$ and $\sigma=-1$ it moves through two arcs on different sides of $w$, each of length $T_1-T_0<\frac\pi2$. So the two arcs do not overlap, not even modulo the identification of $y$ and $-y$. The cone has an angle of at most $\delta$. Therefore the sum over $\sigma$ of $\int\lambda_a\,dt$ is at most $L_1\int_0^\delta\sin x\,dx\le\frac12L_1\delta^2$, and in the same way for $\lambda'_b$ with $C_1$. The remaining factor of the integrand in \eqref{eq:kappa} does not depend on $\tau,\tau'$ and lies between $0$ and $W_0$. If we integrate \eqref{eq:twoamp} and add the four integrals, the total loss for a pair $(a,b)$ is at most $W_0\cdot2\cdot(C_1\cdot\frac12L_1\delta^2+L_1\cdot\frac12C_1\delta^2)=2L_1C_1W_0\delta^2$, where the factor $2$ stands for the two roles. Multiplication by $\frac12\rho\cdot\frac1{4\pi}$ gives $e_K$, and \eqref{eq:Klow} follows.

\emph{Conclusion.} Let $\Sigma$ be the set of all pairs $(a,b)$ such that $e_a$ and $e'_b$ are vectors $\tau_i,\tau'_j$ with $\Rf(i,j)<\kappa$. For these pairs $\Rf+K-e_K\ge\kappa$ by (D1). For the other pairs $\Rf(e_a,e'_b)\ge\kappa$: if $e_a$ and $e'_b$ are of the form $\tau_i,\tau'_j$, by definition of $\Sigma$; if exactly one of them is $\pm w$, by (D2); and if both are, then $\Rf(\pm w,\pm w)$ is a combination of values in (D2) with nonnegative coefficients whose sum is at least $1$. So $\Phi(\tau,\tau')\ge\kappa\sum_{a,b}u_au'_b\ge\kappa$.
\end{proof}

The proof shows that the set of pairs for which $K$ is used in (D1) is arbitrary. The programs decide this for each pair.

\section{The computation}\label{sec:comp}

By Proposition~\ref{prop:cert}, Lemma~\ref{lem:dir} and the symmetry in Section~\ref{sec:cert}, Theorem~\ref{thm:main} follows if there is a $\kappa>0$ such that (D1) and (D2) hold, or $\Rf(i,j)\ge\kappa$ for all $i,j$, for all positions with $0\le r\le s<\infty$ and $0\le\Delta\le\pi$ outside a set that is a null set for every $\nu_F\otimes\nu_F$. For each position there are $72\cdot72$ pairs of directions. The functions $\Rf$ and $K$ are continuous functions of the position except on the sets $r=r_C$, $r=r_R$ (and the same for $s$), $r=0$ and $z=z'$, which are such null sets. On the boxes that touch one of the first three sets the programs use the limits from the interior. Near $z=z'$ they do not use $K$.

Two programs verify these conditions. They divide the set of all $(r,s,\Delta)$ into boxes and compute rigorous lower bounds on every box.
\begin{itemize}
\item \texttt{nv} computes for each pair $(i,j)$ an affine lower bound for $\Rf$ and for $K$ on the box (Appendix~\ref{app:nv}). It contains its own functions for sine, cosine and the exponential function, and it subtracts a bound for all rounding errors. It was written by a separate AI session from the written proof only (the original version of Sections~\ref{sec:red} to~\ref{sec:dir}), before that session had seen any other program. After the comparison with the other programs one detail was changed: a value that is not a number now counts as a failure. The whole verification was repeated with this version, which is the published one.
\item \texttt{verify2} was written by the session that found the certificate (Appendix~\ref{app:v2}). It also uses affine bounds for $\Rf$, but it bounds $K$ by lower sums and hands on lists of pairs that still have to be checked. It assumes that the elementary functions of the standard library have relative errors of at most $4\cdot2^{-53}$.
\end{itemize}
The two programs share no code. Table~\ref{tab:runs} shows the results.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & \texttt{nv} & \texttt{verify2} \\ \midrule
parts of the domain & $23\,256$ & $115\,751$ \\
boxes & $13\,778\,882$ & $19\,129\,289$ \\
boxes that failed & $0$ & $0$ \\
verified with $\kappa=$ & $9\cdot10^{-4}$ & a positive number \\
processor time & $21$ minutes & $88$ minutes \\ \bottomrule
\end{tabular}
\caption{The two verifications of the certificate. Each program subtracts a number from every lower bound and requires the result to be positive. This number is $10^{-3}$ for \texttt{nv} and $10^{-7}$ for \texttt{verify2}. The rounding errors are much smaller.}
\label{tab:runs}
\end{table}

\paragraph{Result.} The program \texttt{nv} accepts the certificate on the whole domain. The sum of the rounding errors is less than $3\cdot10^{-8}$ (Appendix~\ref{sec:nvround}), so the conditions of Lemma~\ref{lem:dir} hold with $\kappa=9\cdot10^{-4}$. This proves Theorem~\ref{thm:main}.

The certificate, both programs and scripts that repeat the two verifications are available at \cite{data}. Another program, which was used during the search and computes the values at the vertices of the boxes and bounds for the second derivatives, accepted the certificate as well. It does not reject every invalid input (Section~\ref{sec:ai}), so we do not use it. It is not needed for the proof and is not part of the archive.

\paragraph{How the certificate was found.} The constants \eqref{eq:const} and the multipliers were found by numerical optimization: the table was trained on random pairs of elements, and pairs for which $\Phi$ was small were added again and again. This part need not be trusted.

\section{Lean and tests}\label{sec:tests}

\paragraph{Lean.} Four parts of the written proof were formalized in Lean~4~\cite{Lean} with Mathlib~\cite{Mathlib}: (1) pointwise inequalities from which both parts of Lemma~\ref{lem:one} follow by integration; (2) the last step of the proof of \eqref{eq:pointwise} in both cases, and the formula for the rate at which projected mass passes a moving point; (3) the algebra that leads to the constants in Proposition~\ref{prop:quad}; (4) the inequality \eqref{eq:twoamp}, for which the two cases (a) and (b) were derived from the definition of the amplitudes, and the inequality \eqref{eq:Rlow}, in which the sublinearity of $c_2$ and of the functions $|\tau'\cdot\hat e_l|$ and $|\tau\cdot\hat e'_l|$ is an assumption. The formalization uses only the standard axioms. The reduction to families, the steps with integrals and limits, and the verification of the table are not formalized.

\paragraph{Tests.} The following tests are not part of the proof. They were made to find mistakes, with programs that were written separately from the two programs above. These test programs are not part of the archive. It contains a short program instead that evaluates $\Phi$ for given or random pairs of elements directly from the formulas in Sections~\ref{sec:avg} to~\ref{sec:cert}.
\begin{itemize}
\item $\Phi$ was computed from its definition, without the symmetry, Lemma~\ref{lem:dir} or boxes, for $14.76$ million pairs of elements, including a search for small values. The smallest value was $0.00297$. For the invalid certificate of Remark~\ref{rem:sym} the same method finds negative values, for example $-0.0167$.
\item Proposition~\ref{prop:star} was tested with $22.4$ million evaluations for families of segments that were chosen to make the quotient of the two sides large. The largest quotient was $0.99999999$. So the inequality is nearly sharp, and no violation was found.
\item For twelve true barriers with lengths between $4.80$ and $15.6$ the signs $\iint P\le0$ and $\iint M\ge0$ were confirmed.
\item Families of total length $3.22$ were optimized to have a small deficit ($60.7$ million evaluations). The smallest deficit was $0.354$; the proof gives the much smaller bound $d(F)\ge5.7\cdot10^{-4}$ if one inserts the smallest value of $\Phi$ from above.
\item $37$ altered certificates were given to \texttt{nv}. It rejected $34$ of them. The other three are in fact valid certificates. One of them has the original table and $m=3.221$.
\end{itemize}

\section{Relation to earlier work}\label{sec:prior}

Jones~\cite{Jones} proved the bound $\pi$, half of the perimeter, by integrating the lengths of the projections over all directions (we know this paper from \cite{KMOP,KP}). Kawamura, Moriyama, Otachi and Pach~\cite{KMOP} gave the first improvement of this bound that needs no assumption on the shape or the position of the barrier. They showed that two parts of a barrier that face each other have overlapping projections in some directions. This gives the bound $2.00002$ for the unit square and, for every convex set that is not a triangle and hence also for the disc, an improvement by a positive number that was not computed \cite[Theorem 3]{KMOP}. Kiderlen and Pausinger~\cite{KP} gave the first explicit improvement for the disc. Steinerberger~\cite{St} proved a stability result for the inequality of Jones. Tanaka~\cite{Tanaka} proved the bound $\pi+8.94\cdot10^{-5}$ in Lean for barriers that are countable unions of curves; the proof uses six caps of the disc whose projections change places. A preprint of Wang~\cite{Wang}, which appeared on 25 December 2026 and was found during the final check of this paper, proves the bound $2.3001$ for barriers of the unit square that lie inside the square.

This work follows the author's paper on the unit square~\cite{Sq}, which was written after reading Kiderlen's preprint~\cite{Kid} and uses several ideas from it. In detail:
\begin{itemize}
\item The deficit, Lemma~\ref{lem:red} with its proof and Corollary~\ref{cor:red} are from \cite[Section 2]{Kid} (Lemma 2 and the paragraph after it), formulated for the disc. Kawamura et al.\ use a different reduction, which applies to countable unions of curves of finite length.
\item The shears, the comparison of a centre with many leaves, the packing of projected mass \cite[Section 4.1]{Kid} and the counting of pairs that change their order are from \cite{Kid}. For finitely many intervals of equal length the packing and the counting of pairs occur already in the proof of \cite[Lemma 8 of the arXiv version]{KMOP}. The inequality $Y\le Z$ in the proof of Lemma~\ref{lem:one} is the bound for the displacement in \cite[Section 4.1]{Kid}, and for weights equal to $1$ part (i) of the lemma follows from the inequality \cite[(5)]{Kid} for forests of comparisons. The weight $1/(\max(v,t_0)-h)$ of a leaf is a constant multiple of the weight in \cite[Appendix B.2]{Kid}. The skeleton of Lemma~\ref{lem:one} and Proposition~\ref{prop:star} is the star inequality of~\cite{Sq}. In \cite{Kid} only the smallest amplitude on the whole interval of directions is counted. In \cite{Sq} the amplitudes are followed exactly, but decreasing amplitudes cause additional loss terms. Here the amplitudes are frozen at their smallest \emph{future} value, and the overlap is weighted with a function $\lambda(k)$ of the direction. This removes the loss terms.
\item An average over directions that leads to an inequality for pairs of elements occurs in \cite[Appendix D]{Kid} for sets that consist of horizontal and vertical parts inside the square, and in \cite{Sq} for a finite set of coordinate systems. For the disc, Nowicki \cite[Section 2.5]{Now} applies an estimate for four caps at the boundary in every rotated position and averages over all rotations; an inequality there bounds how often the same part of the barrier is counted. Wang~\cite{Wang} integrates over all directions and counts pairs of points with equal projections, for barriers inside the unit square; the estimate there is a different one. The average over all lines of the square of the number of intersections is also a double integral over pairs of elements, see~\cite[Section 1.2]{StQ}. In this paper Proposition~\ref{prop:star} is averaged over all rotations. For the disc the linear term is then a constant.
\item The covering inequality \eqref{eq:cover} with test functions and its error term are from \cite[(4) and Section 6]{Kid}. Multipliers that depend on a second element of the barrier are the method of~\cite{Sq}. The use of multipliers itself is the usual duality of linear programming. A table that rotates with the element was made for this paper.
\end{itemize}
We have not found the frozen amplitudes with a weight $\lambda$, the quadratic inequality of Proposition~\ref{prop:quad} for the disc and the rotating table in the literature that we searched. This does not mean that they do not exist elsewhere. The papers \cite{KMOP,Kid,KP} were read by the AI system through detailed reports on the full texts that were made by a helper program of the same system; before publication the full texts of these three papers were read again directly and compared with the statements in this section. The references to theorems in the books \cite{Federer,Mattila} are quoted from \cite{Kid}. The proof overview that accompanies~\cite{Tanaka} was read completely. Of \cite{Now} only the first two sections were read, of \cite{St,StQ} the introductions, and of \cite{Wang} the introduction and the parts that concern the method. The paper~\cite{Makai} was not available to us. According to~\cite{Gon} the shape of the shortest known barrier was known before, and the contribution of that record is a certified value of its length.

The bounds in Table~\ref{tab:bounds} are the best ones that we found in searches between 24 and 26 December 2026 (Hexagon, Palomar, arXiv, Zenodo, GitHub and web search).

\section{Limits of the method}\label{sec:limits}

The value $3.22$ is not the limit of the method. Numerical experiments, which prove nothing, suggest that the method in its present form, with one centre and constants as in \eqref{eq:const}, can give about $3.237$. If $m$ is increased by $0.01$, the smallest value of $\Phi$ decreases by about $0.0045$. The distance to the length $4.7998\ldots$ of the shortest known barrier remains large. In the experiments even a hypothetical inequality that counts all pairs without any loss gave less than $4$, so we do not expect that this method can close the gap.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The method, the proof, the certificate, the programs, the formalization, the tests and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code from 24 to 26 December 2026. The work was divided among several sessions. A session is a separate conversation with the AI system. It knows the work of the other sessions only from files and from the messages that it receives. One session developed the method and wrote the proof, the certificate and the program \texttt{verify2}. It also found and corrected the mistake described in Remark~\ref{rem:sym}. A separate session derived all steps of the proof again, formalized the parts named in Section~\ref{sec:tests}, wrote the program \texttt{nv} before it looked at the other programs, made the tests of Section~\ref{sec:tests} and compared the statements about earlier work with the sources. It found no error in the lemmas and propositions. It found inaccurate statements in the explanation, for example one about the origin of Lemma~\ref{lem:red} and places where the share of Kiderlen's work was not described sufficiently, and a program that did not reject invalid input. The statements are corrected here, and the program is not used. A third session coordinated the work, wrote this text and prepared the programs for publication. A fourth session, which had not taken part in the earlier work, checked the text and the archive before publication: it derived the formulas again from the paper alone and confirmed them with a program of its own, ran both programs on the whole domain, compiled the Lean files again and compared the statements about earlier work with the sources. It found no error in the lemmas and propositions, but inaccurate or ambiguous sentences and places where the shares of Kawamura et al., Kiderlen, Makai and Nowicki were not described sufficiently; these are corrected here.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI, decided to work in parallel on three problems that the AI system had recommended, among them this one, started the research session and the verification session on a personal computer (the instructions for both were drafted by the AI system), suggested two ways of dividing the computing time among the projects, asked the AI system to choose and approved its choice, which gave priority to those closest to a result, approved the long computations of the verification, asked how far the method can go (Section~\ref{sec:limits}), asked that Lean be used in the verification where it is needed or recommended, and decided to publish the result.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematical argument personally. The claim that the theorem is correct rests on the written proof and on the programs, which anyone can read and run. The proof and its verification were produced by the same AI model, so errors that this model tends to overlook could have remained undetected. No mathematician has reviewed the paper so far. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.

\appendix

\section{Format of the certificate}\label{app:format}

The file \texttt{E322.bin} has $1\,842\,340$ bytes. Everything is little-endian without padding. The file contains, in this order:
\begin{enumerate}
\item eight bytes: the seven characters \texttt{ODISC01} and a zero byte;
\item five integers with $32$ bits: $24$ (the number of rows $\alpha_j$ for a half turn), $36$ (test directions), $41$ (knots), $24$ (radii) and $0$;
\item nine double precision numbers: $m,k_0,k_1,\gamma,h,t_0,r_C,r_R,\rho$;
\item the $24$ radii as double precision numbers;
\item the multipliers $V[n][j][l][q]$ as single precision numbers, $0\le n<24$, $0\le j\le12$, $0\le l<36$, $0\le q\le40$, where the last index changes fastest.
\end{enumerate}
The SHA-256 value of the file is
\begin{center}\small\texttt{4bf38e49f39a2ebb90eaae30a1106a0fe8991a8b94ed7cd0f39d7e1e771ac150}.\end{center}

\section{The program \texttt{nv}}\label{app:nv}

We describe the lower bounds in \texttt{nv}. The polar angle of $z$ is $0$. All angles that occur have the form $(y+n)\delta$ with an integer $n$ and $\Delta=y\delta$, $0\le y\le72$.

\subsection{Domain and boxes}

Let $0=R_0<R_1<\dots<R_{23}=6$ be the radii of Section~\ref{sec:cert}. The set $\{0\le r\le s\}\times\{0\le y\le72\}$ is covered by cells of four types.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
type & coordinates & covers \\ \midrule
0 & $(r,s,y)$ & $r\in[R_n,R_{n+1}]$ and $s\in[R_{n'},R_{n'+1}]$ with $n\le n'$, $n'\ge1$, or $s\in[6,12]$ \\
1 & $(\xi,s,y)$, $r=\xi s$ & $s\in[0,R_1]$, $0\le\xi\le1$ \\
2 & $(r,y)$ & $r\in[R_n,R_{n+1}]$, all $s\ge12$ \\
3 & $(y)$ & all $r,s\ge6$ \\ \bottomrule
\end{tabular}
\end{center}
There are $323$ cells. Each is divided into $72$ parts by the integers $y$, which gives $23\,256$ parts. A box is given by integers that describe its position in the binary subdivision of a part, and it is only divided into halves. For every part the program adds the volumes of the accepted boxes, and of boxes with $r\ge s$ that are skipped, as $128$-bit integers and checks that the sum is exactly the volume of the part.

Consider a box with the centre $(r_c,s_c,y_c)$ and the half widths $h_r,h_s,h_y$, and let $(\xi_r,\xi_s,\eta)$ be the coordinates relative to the centre. For all $i,j$ the program computes numbers such that on the whole box
\begin{equation}\label{eq:affine}
\Rf(i,j)\ge c+g_r\xi_r+g_s\xi_s+g_y\eta-\epsilon ,
\end{equation}
and in the same way for $K(\tau_i,\tau'_j)$. The minimum of the right-hand side is $c-|g_r|h_r-|g_s|h_s-|g_y|h_y-\epsilon$. The slopes may be arbitrary numbers; $c$ and $\epsilon$ are chosen such that \eqref{eq:affine} holds.

\subsection{\texorpdfstring{The part $\Rf$}{The part R}}\label{sec:nvR}

With $J=\cos(\delta/2)/(2m)$ and $I_i(r)=\frac\pi{36}\sum_l\int_{-1}^1V_l(r,\tau_i;p)\,dp$ we have
\[
\Rf(i,j)=\kappa_0^*+J\,[I_i(r)+I_j(s)]-A_2c_2((y+j-i)\delta)-\tfrac\pi{72}(Q_1+Q_2),
\]
\begin{align*}
Q_1&=\sum_lV_l\bigl(r,\tau_i;\,s\cos((y-2l-1)\delta)\bigr)\,|\cos((y+j-2l-1)\delta)|,\\
Q_2&=\sum_lV_l\bigl(s,\tau'_j;\,r\cos((y+2l+1)\delta)\bigr)\,|\cos((y+2l+1-i)\delta)| .
\end{align*}
Here $c_2$ is considered as an even function of the angle with period $\pi$.
\begin{enumerate}
\item $I_i$ is affine in $r$ on a cell.
\item We have $c_2''=[\sin\gamma_0-(\frac\pi2-\gamma_0)\cos\gamma_0]/\pi\le1/\pi$ on $[0,\frac\pi2]$ and $c_2'=0$ at both ends. So the periodic function is continuously differentiable, and $c_2(\gamma_c+\eta\delta)\le c_2(\gamma_c)+c_2'(\gamma_c)\,\delta\eta+\delta^2h_y^2/(2\pi)$.
\item A factor $|\cos((y_c+n+\eta)\delta)|$ is bounded by an affine function of $\eta$. If the cosine has no zero on the interval, its absolute value is concave there and the tangent is an upper bound. Otherwise $|\sin x|\le|x|$ is used, and the chord of the function $|\eta\delta-\theta_0|$, where $\theta_0$ is the distance to the zero. If $\sin\theta_0=a$, then $a\le\theta_0\le a+a^3/5$ for the values that occur; the difference is added.
\item Let $x=20p$, so that the knots are integers. On a cell $V_l=V_c(x)+\xi_rS(x)$, where $V_c$ and $S$ are piecewise affine functions of $x$. Let $[x_c-h_x,x_c+h_x]$ contain all values of $x$ on the box, let $u$ be the slope of the chord of $V_c$ on this interval, and let $u_0$ be the maximum of $V_c(x)-u(x-x_c)$ at the two ends and at the knots between them. Then $V_c(x)\le u_0+u(x-x_c)$. For any number $\bar s$ we have $\xi_rS(x)\le\bar s\xi_r+h_r\max|S-\bar s|$, where the maximum is again taken at the ends and the knots. The Taylor expansion of $x=20s\cos((y-2l-1)\delta)$ gives an affine function of $\xi_s$ and $\eta$ with an error of at most $20\,\delta h_yh_s\max|\sin|+10(s_c+h_s)\delta^2h_y^2\max|\cos|$. Together this is an affine upper bound for $V_l$. If $|x|\ge21$ on the box, then $V_l=0$.
\item Both factors of a product in $Q_1$ and $Q_2$ are nonnegative, and so are their upper bounds on the box. So the product of the bounds is a bound for the product. Its quadratic part is bounded by its largest absolute value.
\item For the type 1, $r=\xi s$ is expanded in $\xi$ and $s$, and the quadratic part is bounded in the same way.
\item For the types 2 and 3, $V_l(\cdot\,;p)$ in $Q_1$ is replaced by its maximum over all $p$, and terms are omitted for which $|s\cos((y-2l-1)\delta)|>1.05$ for all $s\ge12$ (or $s\ge 6$ for the type 3) and all $y$ of the box. For the type 3 the same is done in $Q_2$ with $r$ in place of $s$. For the type 2, $Q_2$ is bounded as before, with the multipliers for the radius $6$. The bound does not depend on $s$.
\end{enumerate}
The values for the directions $\tau_i$ between two rows of the table are computed with the weights $\sin((3-c)\delta)/\sin3\delta$ and $\sin(c\delta)/\sin3\delta$, $c\in\{0,1,2\}$.

\subsection{The direction of the connecting line and (D2)}\label{sec:nvdir}

We use complex numbers. Let $\mathsf v=z'-z=se^{i\Delta}-r$, $d=|\mathsf v|$, $\psi=\arg\mathsf v$ and $\psi'=\psi-\Delta$; these are the directions of the connecting line seen from the two elements. If $\mathsf v$ changes by $\mathsf D$ and $|\mathsf D/\mathsf v|\le\hat\eta\le\frac12$, then the change $d\psi$ of $\psi$ satisfies
\[
|d\psi-\operatorname{Im}(\mathsf D/\mathsf v)|=|\operatorname{Im}(\log(1+\mathsf D/\mathsf v)-\mathsf D/\mathsf v)|\le\frac{\hat\eta^2}{2(1-\hat\eta)} .
\]
The part of $\mathsf D$ that is linear in the coordinates gives $d\psi=\Psi_r\xi_r+\Psi_s\xi_s+\Psi_y\eta+{}$(remainder) with
\[
\Psi_r=\frac{\sin\psi}d,\qquad\Psi_s=-\frac{r\sin\Delta}{d^2},\qquad\Psi_y=\frac{\delta\,s(s-r\cos\Delta)}{d^2}
\]
at the centre of the box, and the rest of $\mathsf D$ is at most $h_s\delta h_y+\frac12(s_c+h_s)(\delta h_y)^2$. Also $d\psi'=d\psi-\delta\eta$. For the type 1 the same formulas are used with $(\xi,1)$ in place of $(r,s)$ and without the terms for $s$, because the direction of $\mathsf v$ does not depend on the scale; then $d=|e^{i\Delta}-\xi|$. Let $h_\psi$ be the resulting bound for $|d\psi|$, and $h_{\psi'}$ that for $|d\psi'|$. If $d<10^{-3}$, $\hat\eta>\frac12$ or $\max(h_\psi,h_{\psi'})>0.2$, the program does not use $K$ and requires $\Rf(i,j)\ge\kappa$ for all $i,j$.

For (D2) let $\mathsf w(T)=\mathsf w_c+T\mathsf w_c^\perp$, where $\mathsf w_c$ is the direction $\psi_c$ at the centre and $T=\tan(\psi-\psi_c)$. On every sector $\Rf(\cdot,j)$ is extended linearly, so $T\mapsto\Rf(\mathsf w(T),j)$ is piecewise affine. On the interval $|T|\le\tan h_\psi$ the chord between the two ends, minus the sum of the amounts by which the function lies below the chord at the directions $\tau_i$ in between, is a lower bound. The numbers that are subtracted from the bounds are multiplied by the sum of the coefficients of $\mathsf w(T)$ at the ends of the interval. This sum is at least the length of $\mathsf w(T)$ for all $T$ in the interval. So the condition (D2) for the unit vector follows if the result is positive.

\subsection{\texorpdfstring{The part $K$}{The part K}}\label{sec:nvK}

With $k=\tan t$ the integral \eqref{eq:kappa} becomes an integral over $k$. Since $dt=dk/(1+k^2)$ and each amplitude contains a factor $\sqrt{1+k^2}$,
\begin{equation}\label{eq:Kk}
K(\tau_i,\tau'_j)=\frac\rho{8\pi}\sum\int g(v)\,A(k)\,B(k)\,dk,\qquad g(v)=\frac1{\max(v,t_0)-h},
\end{equation}
where the sum runs over the two roles and $\sigma=\pm1$, $v$ is the height of the leaf, $A=\min(\lambda(k)|f|,\lambda(k_1)|\ell|)$ belongs to the leaf and $B=\min(|f|,|\ell|)$ to the centre, with
\[
f=\sin(\psi-i\delta),\qquad\ell=\frac{(1+kk_1)f+\sigma(k_1-k)\cos(\psi-i\delta)}{1+k^2}
\]
for the element $b$ and $\psi',j$ in place of $\psi,i$ for the element $b'$; $A$ and $B$ are $0$ if $f$ and $\ell$ have opposite signs. If $\hat k=\sigma k$, the condition for the heights is $-\cot\psi'<\hat k\le-\cot\psi$ for both roles. The height of the leaf is $-r\cos(\psi-\arctan\hat k)$ if $b$ is the leaf and $s\cos(\psi'-\arctan\hat k)$ if $b'$ is the leaf.

The interval of integration is divided by a fixed grid.
\begin{enumerate}
\item \emph{Dependence on $\psi$.} For fixed $k$ the functions $f$ and $\ell$ are sinusoidal in $\psi$. If $f$ and $\ell$ have the same sign at both ends of the interval $[\psi_-,\psi_+]$ for $\psi$, and $f$ has the same sign at the two ends, then there is no zero in between, $|f|$ and $|\ell|$ are concave, and so are $A$ and $B$. So the affine function through the values at the two ends is a lower bound. If one of these conditions fails, $0$ is used.
\item \emph{Dependence on $k$.} On a grid interval of length $\omega$ the functions $\lambda|f|$ and $\lambda(k_1)|\ell|$ are bounded below by their chords minus $M\omega^2/8$, where $M$ is a bound for the positive part of the second derivative. The minimum of the two chords is concave, so it lies above the chord of the minimum of the values at the two ends. For $|k|\le\frac12$ the positive part of $|\ell|''$ is at most $4|k||N'|$, where $N$ is the numerator of $\ell$.
\item \emph{The weight.} $g$ is constant for $v\le t_0$ and convex and decreasing for $v\ge t_0$. On an interval for $v$ it is bounded below by a constant, a tangent, or a line through the value at the right end with a suitable slope. The height $v$ is expanded in $k$, the radius and $\psi$ (or $\psi'$) with a bound for the remainder.
\item \emph{Integration.} If $A\ge a_0+a'x-\epsilon_A$, $B\ge b_0+b'x-\epsilon_B$ and $g\ge g_0+g'x$ on a grid interval, where $x$ is measured from its midpoint, then the odd terms cancel and
\[
\int ABg\ge\omega a_0b_0g_0-\tfrac{\omega^3}{12}\bigl(|a'b'|\bar g+|a'g'|\bar b+|b'g'|\bar a\bigr)-\omega(\epsilon_A\bar B+\epsilon_B\bar A)\bar g ,
\]
where bars denote upper bounds of absolute values on the interval.
\item \emph{The ends of the interval of integration.} Grid intervals that lie in the interval of integration for all points of the box are used completely. Between the last grid point $\hat k_a$ and the end $U(\psi)=-\cot\psi$ there is a piece of length $U(\psi)-\hat k_a$. Since $U''=2U(1+U^2)$, this length is at least an affine function of $\psi$ minus $h_\psi^2\max|U|(1+U^2)$. On the piece $A$, $B$ and $g$ are bounded below by constants in $k$. The other end is treated in the same way. The integrand is nonnegative, so omitting a piece still gives a lower bound.
\item \emph{Roles.} An element is used as a centre only if the whole cell lies in $r\le r_C$, and as a leaf only if it lies in $r\le r_R$.
\end{enumerate}
The products of the affine functions are expanded, and all terms in which two or more variations are multiplied are bounded by their largest absolute values. Together with the expansion of $d\psi$ and $d\psi'$ this gives an affine lower bound for $K(\tau_i,\tau'_j)$.

\subsection{Rounding errors}\label{sec:nvround}

Let $\mathsf u=2^{-53}$. The program uses IEEE double precision with rounding to nearest. Sine and cosine for $|x|\le0.8$ and the exponential function for $|x|\le\frac12$ are computed from Taylor polynomials of degree $21$, $20$ and $18$; the omitted terms are smaller than $10^{-22}$, and the total error is less than $10^{-15}$. The trigonometric functions of the other angles follow from symmetries and addition theorems. No inverse trigonometric functions are used. All multipliers are less than $3.13$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
quantity & bound for the absolute error \\ \midrule
$\cos((y+n)\delta)$, $\sin((y+n)\delta)$ & $5\cdot10^{-15}$ \\
weights for the directions $\tau_i$ & $10^{-13}$ \\
$x_c$ and the slopes of $x$ ($s\le12$) & $2\cdot10^{-12}$ \\
$Q_1$, $Q_2$ and their slopes times half widths & $4\cdot10^{-11}$ \\
$\kappa_0^*,A_2,J,e_K$ & $10^{-12}$ \\
direction $\psi_c$ ($d\ge10^{-3}$) & $10^{-10}$ \\
$K$ and its slopes times half widths & $10^{-9}$ \\
values in (D2), after division by numbers $\ge\sin\delta$ & $10^{-8}$ \\ \bottomrule
\end{tabular}
\end{center}
An error of $10^{-11}$ is included in the bound for $x$. The sum of all errors is less than $3\cdot10^{-8}$. The program subtracts a constant from every final lower bound. Its default value is $10^{-7}$, and in the run in Table~\ref{tab:runs} it was $10^{-3}$. A box is accepted only if the comparison ``bound $>0$'' is true, so a value that is not a number would count as a failure.

When the certificate is read, the program checks the header and the length of the file, that all numbers are finite, $V\ge0$, that the radii start with $0$ and increase, the symmetry of the rows $0$ and $12$ bit by bit, $k_0<k_1$, $|k_0|,|k_1|\le\frac12$, $0\le\gamma\le1$, $h<0\le t_0$, $t_0-h\ge0.1$, $r_C\le-h$, $\rho>0$ and $T_1-T_0\le45^\circ$. It decides with integer arithmetic whether $m\ge3.22$.

\section{The program \texttt{verify2}}\label{app:v2}

The program \texttt{verify2} uses the same conditions (D1) and (D2) and its own bounds. It interpolates for $1.1<r<1.14$ as if the radius $1.10001$ were $1.1$. This is a slightly different function $V$, which is also admissible. Let $(r_c,s_c,\Delta_c)$ be the centre of a box and $h_r,h_s,h_\Delta$ the half widths.

\paragraph{The part $\Rf$.} Let the owner of the test function have the radius $R_c+dR$ and the other element the radius $Q_c+dQ$, and let $\epsilon_c+d\epsilon$ be the relative angle. With $\vartheta=\theta_l+\epsilon_c$ the line has the position
\[
p=(Q_c+dQ)\cos(\vartheta+d\epsilon)=p_c+\cos\vartheta\,dQ-Q_c\sin\vartheta\,d\epsilon+\text{error},\qquad p_c=Q_c\cos\vartheta,
\]
where the error is at most $\frac12Q_ch_\epsilon^2+h_Qh_\epsilon$ in absolute value.
On the resulting interval for $p$ and for $|dR|\le h_R$ the function $V_l$ is affine in $dR$ and piecewise affine in $p$. So the smallest number $A$ with $V_l\le A+B(p-p_c)+G\,dR$ is the maximum over finitely many points, for any slopes $B,G$; the slopes of chords are used. The factor $|\cos|$ is bounded by its tangent or, if it can vanish on the box, by a constant. The integral of $V_l$ is affine in the radius, and $c_2''\le1/\pi$ as in Appendix~\ref{sec:nvR}. Together this gives an affine lower bound for $\Rf(i,j)$.

\paragraph{The part $K$.} The variation of the direction of the connecting line is bounded as in Appendix~\ref{sec:nvdir}. The interval $[T_0,T_1]$ is divided into small intervals. For each of them the program checks whether the leaf has height $\ge0$ and the centre height $\le0$ for all points of the box and all times of the interval. If this is certain, it adds the length of the interval times lower bounds for the two amplitudes and for $1/(\max(v,t_0)-h)$. An amplitude is the minimum of multiples of two sines. If a sine has the same sign at both ends of its interval, whose length is less than $\pi$, then the smallest absolute value is attained at an end; if the sign changes or if the two sines have opposite signs, $0$ is used. The function $\lambda(\tan t)/\cos t$ is increasing on $[T_0,T_1]$, which the program checks. The omitted intervals have a nonnegative contribution, so the sum is a lower bound for $K$ on the whole box.

\paragraph{Lists of pairs.} A pair of directions that satisfies (D1) on a box satisfies it on every part of the box, so it is not checked again. The same is true for (D2). If pairs remain, the box is divided into halves, and the remaining pairs are handed on, together with the parts of (D2) that have not been verified and with the information whether $K$ has been used for any pair on a larger box. If $K$ has been used, (D2) must be verified. The program stops with an error if it would use $K$ without this. If the distance of the two points can be smaller than $0.08$ or if neither element can be a centre, $K$ is not used.

\paragraph{Far elements.} For $s>24.2$ at most one of the test directions of $b$ sees $b'$, because $2\arcsin(1.05/24.2)<5^\circ$. This term is bounded by the maximum of $V_l(p)(|\sin\beta'_j|+|p|/24.2)$ over $p$, where $\beta'_j=j\delta$ is the angle between $z'$ and $\tau'_j$. The multipliers of $b'$ do not depend on its position. (The program assumes, without checking it, that the last radius of the table is less than $24.2$; here it is $6$.) If both elements are far away, both terms are bounded in this way.

\paragraph{Rounding errors.} The program uses IEEE double precision without contraction to fused operations. We assume that the errors of the functions $\sin$, $\cos$, $\operatorname{atan2}$, $\exp$, $\tan$ and of the square root are at most $4\,\mathsf u$ times the result. In a comparison with a library for ball arithmetic at $120\,000$ points all errors were less than $1.13\,\mathsf u$ times the result. A value $\Rf(i,j)$ is a sum of at most $200$ terms with at most $20$ operations each, and the sum of the absolute values is at most $100$. A value $K$ is a sum of at most $832$ terms with a sum of at most $1$. All errors together are less than $10^{-10}$, and the program subtracts $10^{-7}$ from every lower bound.

\end{document}